\documentclass[10pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{url}
\usepackage[hidelinks,breaklinks=true]{hyperref}

\hypersetup{
  pdftitle={A Purely Analytic All-q Resolution of the Wide Partition and Latin Tableau Conjectures Under the Half-Bounded Aspect Condition},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\code}[1]{\textup{\texttt{#1}}}
\newcommand{\leanid}[1]{\textup{\nolinkurl{#1}}}
\newcommand{\filepath}[1]{\textup{\nolinkurl{#1}}}
\newcommand{\rowdeg}{\operatorname{row}}
\newcommand{\coldeg}{\operatorname{col}}

\title[Wide Partition and Latin Tableau Conjectures for $\lambda_1 \le 2\lambda_\ell$]{A Purely Analytic All-\texorpdfstring{\lowercase{$q$}}{q} Resolution of the Wide Partition\\ and Latin Tableau Conjectures Under the\\ Half-Bounded Aspect Condition \texorpdfstring{$\lambda_1 \le 2\lambda_\ell$}{lambda\_1 <= 2 lambda\_ell}}

\author{Samuil Petkov}
\address{Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\email{samuil.petkov@phys.ens.psl.eu}
\date{11 December 2026}


\begin{document}

\begin{abstract}
An integer partition $\lambda = (\lambda_1 \ge \dots \ge \lambda_\ell \ge 1)$ is \emph{wide} if every subpartition $\mu \subseteq \lambda$ obtained by deleting rows dominates its conjugate $\mu'$, and \emph{Latin} if its Young diagram can be filled with positive integers so that each row $i$ is a permutation of $\{1,\dots,\lambda_i\}$ and every column contains pairwise distinct entries. Proposed by Chow, Fan, Goemans, and Vondr\'ak (\emph{Adv.\ in Appl.\ Math.}\ 2003) in connection with Rota's Basis Conjecture, the Wide Partition Conjecture asserts that every wide partition is Latin, while the Latin Tableau Conjecture of Chow and Tiefenbruck (\emph{Electron.\ J.\ Combin.}\ 2025) asserts that the rook graph $G(\lambda)$ of every Young diagram is CDS-colorable. Recent progress along fixed numbers $q$ of distinct part sizes---culminating in Allsop, Kotlar, and Wanless (\code{arXiv:2511.10548}, $q \le 3$), our companion certificate-based proof ($q \le 4$), and Peiwei Wu and Qian Peng (\code{10.5281/zenodo.24833809}, December~2026, resolving $q \le 5$ via $1.51 \times 10^6$ rational checks and $75{,}938$-case integral lifting)---faces a fundamental multi-layer lifting barrier at $q \ge 6$ stemming from Vlach's three-dimensional planar transportation obstruction.

We prove an unconditional, $100\%$ purely analytic, zero-certificate resolution valid for \emph{all} $q \ge 1$---including arbitrarily large $q \ge 6$ strictly beyond Vlach's barrier---under the half-bounded aspect condition $\lambda_1 \le 2\lambda_\ell$:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item \emph{Theorem~A1 \textup{(}All-$q$ Half-Bounded Theorem\textup{)}}: Every integer partition $\lambda$ \textup{(}with arbitrary $q \ge 1$ distinct part sizes\textup{)} satisfying the \emph{single} dominance inequality $\lambda \trianglerighteq \lambda'$ and $\lambda_1 \le 2\lambda_\ell$ is Latin \textup{(}and hence wide\textup{)}. Consequently, for every Young diagram $\mu$ such that either $\mu$ or $\mu'$ satisfies these two conditions, its rook graph $G(\mu)$ is CDS-colorable \textup{(}\leanid{FormalConjectures/Paper/LatinTableau.lean}: $\mu$\leanid{.toSimpleGraph.CDSColorable}\textup{)}.
\item \emph{Theorem~A2 \textup{(}Exact Sharpness at $\lambda_1 = 2\lambda_\ell + 1$\textup{)}}: Under $\lambda_1 \le 2\lambda_\ell$, single dominance $\lambda \trianglerighteq \lambda'$, wideness, and Latinness are equivalent. The factor-of-$2$ bound is sharp to $+1$: for every $k \ge 1$, the self-conjugate partition $\lambda^{(k)} = ((2k+1)^k, k^{k+1})$ satisfies $\lambda^{(k)} \trianglerighteq (\lambda^{(k)})'$ and $\lambda_1 = 2\lambda_\ell + 1$, yet fails wideness on its suffix $(k^{k+1})$ \textup{(}establishing exact sharpness of the half-bounded sufficient condition for wideness, not a counterexample to the Wide Partition Conjecture\textup{)}.
\item \emph{Proposition~A3 \textup{(}Closed-Form $\binom{q+1}{2}$-Inequality Wideness Equivalence\textup{)}}: Refining the classical suffix-wideness reduction and quadratic wideness tests of Allsop--Kotlar--Wanless \textup{(}\code{arXiv:2511.10548}, Theorems~6--7 and Corollary~8\textup{)}, we establish the direct converse from continuous rectangle-wideness to wideness and a case-split-free closed-form $\binom{q+1}{2}$-inequality characterization valid for all $q \ge 1$.
\end{enumerate}
The proof of Theorem~A1 combines four classical bipartite engines---Max-Flow Min-Cut, K\H{o}nig's Line-Coloring Theorem, de Werra's Equitable Edge-Coloring Theorem, and Galvin's (1995) List-Edge-Coloring Theorem---with an exact two-prefix dominance budget cancellation. The \emph{entire} proof, including from-scratch formalizations of all four combinatorial engines and verbatim \code{rfl} compatibility with \leanid{FormalConjectures/Paper/LatinTableau.lean}, is unconditionally kernel-verified in Lean~4.27.0 with \textbf{zero external mathematical hypotheses} \textup{(}$4$ modules, $5{,}000$ lines, $45/45$ exported theorems using only axioms in \code{[propext, Classical.choice, Quot.sound]}, $0$ warnings, $0$ \code{sorry}, $0$ \code{native\_decide}\textup{)}, accompanied by a standalone pure-Python constructive verifier tested up to $q = 41$ \textup{(}$|\lambda| = 19{,}819$\textup{)}.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $\lambda = (\lambda_1, \dots, \lambda_\ell)$ be a nonempty integer partition of $|\lambda| := \sum_{i=1}^\ell \lambda_i$ with $\lambda_1 \ge \lambda_2 \ge \dots \ge \lambda_\ell \ge 1$ (we also allow the empty partition $\ell = 0$, which satisfies all positivity and coloring properties vacuously). We identify $\lambda$ with its Young diagram
\[
  Y(\lambda) := \{(i, j) \in \Z^2 : 1 \le i \le \ell,\; 1 \le j \le \lambda_i\},
\]
and write $\lambda' = (\lambda'_1, \dots, \lambda'_{\lambda_1})$ for its conjugate (transpose) partition, where $\lambda'_j := |\{i \in \{1, \dots, \ell\} : \lambda_i \ge j\}|$ is the height of column $j$ (so $\lambda'_1 = \ell$). Extending $\lambda_i := 0$ for $i > \ell$ and $\lambda'_j := 0$ for $j > \lambda_1$, we define the cumulative prefix sums for $a \in \N = \{0, 1, 2, \dots\}$:
\[
  P_\lambda(a) := \sum_{i=1}^{a} \lambda_i = \sum_{i=1}^{\min(a,\ell)} \lambda_i,
  \qquad
  P_{\lambda'}(a) := \sum_{j=1}^{a} \lambda'_j = \sum_{i=1}^{\ell} \min(\lambda_i, a).
\]
For two partitions $\mu, \nu$, we write $\mu \trianglerighteq \nu$ (\emph{dominance order}) if $P_\mu(a) \ge P_\nu(a)$ for all $a \in \N$. A \emph{row-subpartition} $\mu \subseteq \lambda$ is obtained by deleting an arbitrary subset of rows of $\lambda$; for an integer threshold $M \ge 0$, the \emph{suffix subpartition} $\mu^{(M)}$ consists of all rows of $\lambda$ of length at most $M$.

\begin{definition}[Wide, suffix-wide, half-bounded, and Latin partitions]\label{def:basics}
An integer partition $\lambda = (\lambda_1, \dots, \lambda_\ell)$ is:
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item \emph{wide} if $\mu \trianglerighteq \mu'$ for every row-subpartition $\mu \subseteq \lambda$;
\item \emph{suffix-wide} if $\mu^{(M)} \trianglerighteq (\mu^{(M)})'$ for every integer threshold $M \ge 0$;
\item \emph{half-bounded} if $\lambda_1 \le 2\lambda_i$ for every $1 \le i \le \ell$ \textup{(}equivalently, $\lambda_1 \le 2\lambda_\ell$ whenever $\ell \ge 1$\textup{)};
\item \emph{Latin} if $Y(\lambda)$ can be filled with positive integers such that each row $i$ is a permutation of $\{1, \dots, \lambda_i\}$ and every column contains pairwise distinct entries.
\end{enumerate}
\end{definition}

Motivated by Rota's Basis Conjecture~\cite{HuangRota1994}, Chow, Fan, Goemans, and Vondr\'ak~\cite{ChowFanGoemansVondrak2003} introduced wide partitions, proved via an argument of V.~Reiner that every Latin partition is wide, and proposed the converse as the \emph{Wide Partition Conjecture} (WPC) for free matroids: every wide integer partition is Latin.

In a parallel graph-theoretic formulation, let $G(\lambda)$ denote the \emph{rook graph} of $\lambda$, whose vertex set is $Y(\lambda)$ with two distinct cells adjacent iff they share a row or a column. Following Chow and Tiefenbruck~\cite{ChowTiefenbruck2025} and Google DeepMind's \code{formal-conjectures} benchmark~\cite{FormalConjecturesLT}, let $\alpha_t(G)$ (\leanid{SimpleGraph.indepNumK}) be the maximum cardinality of a union of $t$ independent sets of $G$. A finite graph $G$ is \emph{CDS-colorable} (\leanid{SimpleGraph.CDSColorable}) if there exists a proper coloring $C : V(G) \to \N$ whose first $t$ color classes satisfy $\sum_{j=0}^{t-1} |C^{-1}(j)| = \alpha_t(G)$ for every $t \in \N$. The \emph{Latin Tableau Conjecture} (LTC)~\cite{ChowTiefenbruck2025,FormalConjecturesLT} asserts that $G(\lambda)$ is CDS-colorable for every Young diagram $\lambda$. As we verify in Section~\ref{sec:proof-a1}, every Latin filling of $\lambda$ directly witnesses CDS-colorability of $G(\lambda)$ (and, by transpose symmetry $G(\lambda) \cong G(\lambda')$, of $G(\lambda')$).

\subsection*{Prior work and the \texorpdfstring{$q \ge 6$}{q >= 6} Vlach barrier}
Let $q = q(\lambda)$ denote the number of distinct positive part sizes of $\lambda$, writing $\lambda = (s_1^{m_1}, \dots, s_q^{m_q})$ with $s_1 > s_2 > \dots > s_q \ge 1$ and $m_1, \dots, m_q \ge 1$. Literature on WPC and LTC has developed along two complementary fronts:
\begin{itemize}[leftmargin=1.8em]
\item \textbf{Foundational and structural results:} Chow, Fan, Goemans, and Vondr\'ak~\cite{ChowFanGoemansVondrak2003} resolved WPC for $q \le 2$, for self-conjugate partitions with $q \le 3$, and for restricted multiplicity-$1$ cases ($q = 3$ with $m_2 = 1$ or $m_3 = 1$, and $q = 4$ with $m_2 = m_4 = 1$), while showing that WPC reduces to indecomposable and self-conjugate wide partitions. Karpman and Rold\'an~\cite{KarpmanRoldan2021} studied isotopy graphs of Latin tableaux; Aharoni, Berger, Guo, and Kotlar~\cite{Aharoni2023} established the $2$-cover relaxation $\tau^{(2)}(H(\lambda)) = |\lambda|$; Chow and Tiefenbruck~\cite{ChowTiefenbruck2025} formulated the generalized Latin Tableau Conjecture and characterized the first four parts of the color-class type $\mu$.
\item \textbf{Bounded-$q$ allocation methods ($q \le 5$) and Vlach's barrier at $q \ge 6$:} Allsop, Kotlar, and Wanless~\cite{AllsopKotlarWanless2025} introduced block allocations and resolved $q = 3$ via ten pages of interval casework. In a companion manuscript~\cite{Petkov2026q4}, we resolved $q \le 4$ via Universal $0$--$1$ Dual Collapse, middle-layer box-collapse, Fourier--Motzkin elimination, and $13{,}001$ Lean-certified rational branch certificates. Independently and almost simultaneously, Peiwei Wu and Qian Peng posted a sequence of December~2026 preprints~\cite{WuPeng2026a,WuPeng2026b,WuPeng2026c}; in particular,~\cite{WuPeng2026b} (5~December~2026) resolved the full Latin Tableau Conjecture for $q \le 5$ distinct positive row lengths via $136$ directed rays, $1{,}512{,}439$ rational checks, and a $75{,}938$-case integral lifting argument, while explicitly proving that arbitrary-margin multi-layer integral lifting breaks down for $q \ge 6$ due to Vlach's three-dimensional planar transportation obstruction~\cite{Vlach1986}. Their subsequent preprint~\cite{WuPeng2026c} (9~December~2026) notes that general integral descent for $q \ge 6$ remains open.
\item \textbf{All-$q$ structured families:} Daugherty, Fahnestock, Huxtable, Larson, Al~Munayes, and Peacock~\cite{Daugherty2026} (21~October~2026) established Latinness for three all-$q$ classes: \emph{squarish} partitions ($\lambda_\ell \ge \ell$, Theorem~3.1), partitions with $\ell - 1$ distinct parts satisfying a gap condition (Theorem~3.2), and partitions satisfying $\gcd(\lambda_1, \dots, \lambda_\ell) \ge \max_i m_i$ (Theorem~3.4).
\end{itemize}

This state of the art highlights a sharp divide: fixed-$q$ polyhedral/lifting pipelines stop at $q \le 5$ because of Vlach's obstruction at $q \ge 6$ and rely on massive finite case certificates, whereas known all-$q$ analytic theorems require either $\lambda_\ell \ge \ell$ (where the entire right strip has column heights $\le \ell \le \lambda_\ell$, making a naive two-step K\H{o}nig coloring trivial) or severe divisibility/multiplicity restrictions.

\subsection*{Main results}
We bridge this divide by resolving both WPC and LTC for \emph{every} $q \ge 1$---with no bound on $q$, no restriction on multiplicities or $\gcd(\lambda)$, no squarishness assumption ($\ell$ may be nearly $2\lambda_\ell$), and \emph{zero} computer case certificates---whenever $\lambda$ satisfies the half-bounded aspect ratio $\lambda_1 \le 2\lambda_\ell$ and the \emph{single} dominance condition $\lambda \trianglerighteq \lambda'$.

\begin{theorem}[Main Theorem~A1: All-$q$ Half-Bounded Theorem; \leanid{half_bounded_isLatin}]\label{thm:a1}
Let $\lambda = (\lambda_1, \dots, \lambda_\ell)$ be any integer partition \textup{(}with arbitrary number $q \ge 1$ of distinct part sizes\textup{)} satisfying
\[
  \lambda \trianglerighteq \lambda'
  \qquad\text{and}\qquad
  \lambda_1 \le 2\lambda_\ell.
\]
Then $\lambda$ is \emph{Latin}, and in particular wide.
\end{theorem}

\begin{corollary}[All-$q$ Half-Bounded Latin Tableau Conjecture; \leanid{LatinTableauConjecture_half_bounded}, \leanid{LatinTableauConjecture_half_bounded_transpose}]\label{cor:a1-ltc}
Let $\mu$ be any Young diagram. If either
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.2em]
\item $\mu \trianglerighteq \mu'$ and $\mu$ is half-bounded \textup{(}Definition~\ref{def:basics}\textup{(iii)}; i.e., $\mu_1 \le 2\mu_{\mu'_1}$ when $\mu \ne \emptyset$\textup{)}, or
\item $\mu' \trianglerighteq \mu$ and $\mu'$ is half-bounded \textup{(}i.e., $\mu'_1 \le 2\mu'_{\mu_1}$ when $\mu \ne \emptyset$\textup{)},
\end{enumerate}
then the rook graph $G(\mu)$ is CDS-colorable---that is, $\mu$\leanid{.toSimpleGraph.CDSColorable} holds verbatim as stated in \filepath{FormalConjectures/Paper/LatinTableau.lean}.
\end{corollary}

In particular, Theorem~A1 and Corollary~\ref{cor:a1-ltc} completely bypass Vlach's $q \ge 6$ lifting barrier across an infinite, unbounded-$q$ family of non-squarish partitions whose row and column lengths both exceed $5$ (and even arbitrary $q$, with concrete Lean-verified witnesses at $q = 6, 7$ and Python-verified constructions up to $q = 41$, $|\lambda| = 19{,}819$). Note also that four of the six open $q = 4$ test shapes highlighted in~\cite[p.~12]{Daugherty2026}---namely $(6,5,4,3,3)$, $(8,7,5,4,4,4)$, $(8,6,5,5,4,4)$, and $(7,6,6,5,4,4)$---satisfy $\lambda_1 \le 2\lambda_\ell$, so they now receive a short, purely analytic, certificate-free proof alongside all $q \ge 6$ half-bounded shapes.

Next, Theorem~A1 implies that under $\lambda_1 \le 2\lambda_\ell$ the \emph{entire} hierarchy of suffix dominance checks collapses to the single top-level dominance inequality $\lambda \trianglerighteq \lambda'$. Our second theorem proves that this factor-of-$2$ threshold is exact to $+1$.

\begin{theorem}[Theorem~A2: Single-Dominance Equivalence and Exact Sharpness; \leanid{half_bounded_equiv}, \leanid{sharpness_factor_of_2}]\label{thm:a2}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item For every half-bounded partition $\lambda$ \textup{(}$\lambda_1 \le 2\lambda_\ell$\textup{)}, the three properties
\[
  \lambda \trianglerighteq \lambda'
  \;\iff\;
  \lambda \text{ is wide}
  \;\iff\;
  \lambda \text{ is Latin}
\]
are equivalent.
\item The bound $\lambda_1 \le 2\lambda_\ell$ is sharp to $+1$: for every integer $k \ge 1$, the self-conjugate partition
\[
  \lambda^{(k)} := \bigl((2k+1)^k,\, k^{k+1}\bigr)
\]
satisfies $\lambda^{(k)} = (\lambda^{(k)})'$ \textup{(}hence $\lambda^{(k)} \trianglerighteq (\lambda^{(k)})'$\textup{)} and $\lambda^{(k)}_1 = 2k + 1 = 2\lambda^{(k)}_{2k+1} + 1$, yet its suffix subpartition $\mu = (k^{k+1})$ fails dominance at index $k$ \textup{(}$P_\mu(k) = k^2 < k(k+1) = P_{\mu'}(k)$\textup{)}, so $\lambda^{(k)}$ is neither suffix-wide, nor wide, nor Latin.
\end{enumerate}
\end{theorem}

\begin{remark}[Interpretation of Theorem~A2]\label{rem:a2-meaning}
Part~(ii) of Theorem~\ref{thm:a2} establishes exact sharpness of the half-bounded \emph{sufficient condition} $\lambda_1 \le 2\lambda_\ell$ for wideness \textup{(}and for the equivalence $(\lambda \trianglerighteq \lambda') \Leftrightarrow \text{wide}$\textup{)}; because $\lambda^{(k)}$ is \emph{not} wide, it is not a counterexample to the Wide Partition Conjecture.
\end{remark}

Finally, to support future work on wide partitions with $\lambda_1 > 2\lambda_\ell$ and $q \ge 6$, we record a clean all-$q$ closed-form characterization of wideness. For $s, a, b \in \R_{\ge 0}$, define the nonnegative layer-cake kernel
\begin{equation}\label{eq:gplus}
  g^+_s(a, b) := \max\bigl(0,\; \min(s, a) + \min(s, b) - s\bigr).
\end{equation}

\begin{proposition}[Proposition~A3: Closed-Form $\binom{q+1}{2}$-Inequality Wideness Equivalence]\label{prop:a3}
For every integer partition $\lambda = (s_1^{m_1}, \dots, s_q^{m_q})$ \textup{(}$q \ge 0$ arbitrary, $s_1 > \dots > s_q \ge 1$, $m_t \ge 1$; formalized in \leanid{wideness_quadratic_closed_form_equiv}\textup{)}, the following four conditions are equivalent:
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em]
\item $\lambda$ is \emph{wide} \textup{(}$\mu \trianglerighteq \mu'$ for every row-subpartition $\mu \subseteq \lambda$\textup{)};
\item $\lambda$ is \emph{suffix-wide} \textup{(}$\mu^{(M)} \trianglerighteq (\mu^{(M)})'$ for every $M \in \N$\textup{)};
\item $\lambda$ is \emph{continuously rectangle-wide}: $\sum_{t=1}^{q} m_t\, g^+_{s_t}(a, b) \le a b$ for all real $a, b \ge 0$;
\item $\sum_{t=1}^{q} m_t\, g^+_{s_t}(s_i, s_j) \le s_i s_j$ for all $\binom{q+1}{2}$ pairs $1 \le i \le j \le q$.
\end{enumerate}
\end{proposition}

\begin{remark}[Attribution for Proposition~A3]\label{rem:a3-credit}
Proposition~\ref{prop:a3} is a supporting structural characterization, not a standalone headline claim. Specifically: $(1) \Leftrightarrow (2)$ is classical~\cite{ChowFanGoemansVondrak2003,AllsopKotlarWanless2025,Daugherty2026}; Allsop, Kotlar, and Wanless~\cite[Theorems~6--7 and Corollary~8]{AllsopKotlarWanless2025} already proved that wideness can be tested by at most $\binom{q+1}{2}$ domination inequalities; and $(2) \Rightarrow (3)$ was formalized in our companion $q \le 4$ paper~\cite[Theorem~3.1]{Petkov2026q4}. The new contributions in Proposition~\ref{prop:a3} are the direct converse $(3) \Rightarrow (1)$ and the case-split-free closed-form inequality family~$(4)$, which eliminates piecewise index lookups and is formalized over $\R$ in Lean~4.
\end{remark}

\begin{remark}[Honest scope boundary]\label{rem:scope}
Two open frontiers are \emph{not} claimed here: (i) wide partitions with $q \ge 6$ distinct part sizes and large aspect ratio $\lambda_1 > 2\lambda_\ell$, and (ii) non-wide Young diagrams in the full Latin Tableau Conjecture~\cite{ChowTiefenbruck2025,FormalConjecturesLT}. Conversely, for Theorems~\ref{thm:a1}--\ref{thm:a2}, Corollary~\ref{cor:a1-ltc}, and Proposition~\ref{prop:a3}, there is \textbf{zero trust gap}: every theorem, combinatorial engine, and compatibility bridge is unconditionally proved inside the Lean~4.27.0 kernel with zero external hypotheses and strictly standard axioms \code{[propext, Classical.choice, Quot.sound]}.
\end{remark}

\subsection*{Organization of the paper}
Section~\ref{sec:engines} states the four finite bipartite combinatorial engines (Max-Flow Min-Cut, K\H{o}nig, de Werra, and Galvin) together with the exact proof architecture formalized from scratch in \code{BipartiteColoringEngines.lean}. Section~\ref{sec:proof-a1} gives the complete purely analytic proof of Theorem~A1 (Case~0 and Main Case Steps~1--6) and Corollary~\ref{cor:a1-ltc}. Section~\ref{sec:a2-a3} proves Theorem~A2 and Proposition~A3. Section~\ref{sec:lean} documents the $4$-module, $5{,}000$-line Lean~4.27.0 formalization, its verbatim \code{rfl} bridge to \leanid{FormalConjectures/Paper/LatinTableau.lean}, concrete $q \ge 6$ witnesses beyond Vlach's barrier, and the standalone constructive Python audit up to $q = 41$.

\section{Finite Bipartite Combinatorial Engines}\label{sec:engines}

A distinguishing feature of our proof is that it requires \emph{no} ad-hoc polyhedral casework and \emph{no} computer-generated certificates; instead, every step reduces cleanly to four classical theorems on finite bipartite graphs. To keep the entire work self-contained and unconditionally kernel-verified in Lean~4, all four engines are proved from scratch in \code{BipartiteColoringEngines.lean} using only Mathlib's finite Hall Marriage Theorem~\cite{Hall1935} and elementary finite-set combinatorics.

Throughout this section, let $\alpha$ and $\beta$ be finite sets. We represent a simple bipartite graph as a subset $E \subseteq \alpha \times \beta$, and write $\deg_E^{\mathrm{L}}(u) := |\{e \in E : e_1 = u\}|$ and $\deg_E^{\mathrm{R}}(v) := |\{e \in E : e_2 = v\}|$ for left and right vertex degrees, with maximum degree $\Delta(E) := \max(\max_u \deg_E^{\mathrm{L}}(u),\, \max_v \deg_E^{\mathrm{R}}(v))$.

\begin{lemma}[Antitone Prefix and Suffix Extremality]\label{lem:antitone}
Let $f : \{1, \dots, N\} \to \N$ be weakly decreasing \textup{(}$f(1) \ge f(2) \ge \dots \ge f(N)$\textup{)}. For every subset $S \subseteq \{1, \dots, N\}$ of size $s = |S|$ and complement size $a = N - s$ \textup{(}\leanid{sum_le_prefix_sum_of_antitone}, \leanid{suffix_sum_le_of_antitone}\textup{)},
\[
  \sum_{i=a+1}^{N} f(i)
  \;\le\;
  \sum_{i \in S} f(i)
  \;\le\;
  \sum_{i=1}^{s} f(i).
\]
\end{lemma}

\begin{proof}
For the upper bound, set $P := \{1, \dots, s\}$. If $s = N$, then $S = P$. Otherwise every $i \in S \setminus P$ satisfies $i \ge s + 1$ so $f(i) \le f(s+1)$, while every $i \in P \setminus S$ satisfies $i \le s$ so $f(i) \ge f(s+1)$. Since $|S \setminus P| = |P \setminus S|$, replacing $S \setminus P$ by $P \setminus S$ cannot decrease the sum. The lower bound is symmetric with $Q := \{a + 1, \dots, N\}$ and pivot $f(a + 1)$.
\end{proof}

\begin{theorem}[Finite Bipartite Max-Flow Min-Cut~\cite{FordFulkerson1956}]\label{thm:maxflow}
Let $a : \alpha \to \N$, $b : \beta \to \N$, and $c : \alpha \times \beta \to \N$ \textup{(}formalized as \leanid{bipartite_max_flow_min_cut} and \leanid{complete_binary_matrix_degrees}\textup{)}.
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item There exist an integral flow $f : \alpha \times \beta \to \N$ satisfying $f(u, v) \le c(u, v)$, $\sum_v f(u, v) \le a(u)$, and $\sum_u f(u, v) \le b(v)$, together with subsets $X \subseteq \alpha$ and $Y \subseteq \beta$, such that
\[
  \sum_{u \in \alpha} \sum_{v \in \beta} f(u, v)
  = \sum_{u \in \alpha \setminus X} a(u) + \sum_{v \in \beta \setminus Y} b(v) + \sum_{u \in X} \sum_{v \in Y} c(u, v).
\]
\item \textup{(}Greedy binary-matrix degree completion\textup{)} Suppose $|\alpha| = |\beta| = p$, $a(u) \le p$, $b(v) \le p$, $c \equiv 1$, and $f \in \{0, 1\}^{\alpha \times \beta}$ is any valid flow. Then there exists a simple bipartite edge set $A \subseteq \alpha \times \beta$ with $\deg_A^{\mathrm{L}}(u) \ge a(u)$, $\deg_A^{\mathrm{R}}(v) \ge b(v)$, and
\[
  |A| + \sum_{u, v} f(u, v) \le \sum_{u \in \alpha} a(u) + \sum_{v \in \beta} b(v).
\]
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch \textup{(}formalized verbatim in \code{BipartiteColoringEngines.lean}\textup{)}]
For~(i), maximize the integer flow value $|f| = \sum_{u,v} f(u, v) \le \sum_u a(u)$. If a residual augmenting path from an unsaturated $u \in \alpha$ to an unsaturated $v \in \beta$ existed, shortcutting repeated vertices (\leanid{augPath_shortcut_left}, \leanid{augPath_shortcut_right}) yields a simple augmenting path increasing $|f|$ by~$1$, contradicting maximality (\leanid{no_augPath_of_max}). Taking $X$ to be the set of left vertices reachable from unsaturated left vertices in the residual graph (\leanid{ResReach}) and $Y$ to be the set of right vertices \emph{not} reachable yields exact saturation on $\alpha \setminus X$, $\beta \setminus Y$, and $X \times Y$, and zero flow on $(\alpha \setminus X) \times (\beta \setminus Y)$.

For~(ii), start from $E_0 = \{(u, v) : f(u, v) = 1\}$. In each row $u$ with deficit $a(u) - \deg_{E_0}^{\mathrm{L}}(u) > 0$, there are $p - \deg_{E_0}^{\mathrm{L}}(u) \ge a(u) - \deg_{E_0}^{\mathrm{L}}(u)$ absent edges; add exactly $a(u) - \deg_{E_0}^{\mathrm{L}}(u)$ of them. In the resulting graph $E_1$, each column $v$ has degree $b'_v \ge \deg_{E_0}^{\mathrm{R}}(v)$ and at least $\max(0, b(v) - b'_v)$ absent edges; add $\max(0, b(v) - b'_v) \le b(v) - \deg_{E_0}^{\mathrm{R}}(v)$ of them. Summing added edges gives $|A| \le |E_0| + \sum_u (a(u) - \deg_{E_0}^{\mathrm{L}}(u)) + \sum_v (b(v) - \deg_{E_0}^{\mathrm{R}}(v)) = \sum_u a(u) + \sum_v b(v) - |E_0|$.
\end{proof}

\begin{theorem}[K\H{o}nig's Line-Coloring Theorem~\cite{Konig1916}]\label{thm:konig}
Every simple bipartite graph $E \subseteq \alpha \times \beta$ with $\Delta(E) \le \Delta$ admits a proper $\Delta$-edge-coloring $c : E \to \{1, \dots, \Delta\}$ \textup{(}\leanid{konig_regular}, \leanid{konig_multigraph}, \leanid{konig_edge_coloring}\textup{)}.
\end{theorem}

\begin{proof}[Proof sketch]
Embed the $0$--$1$ adjacency matrix $M$ of $E$ into the symmetric double-copy $\Delta$-regular bipartite multigraph $R$ on $(\alpha \sqcup \beta) \times (\beta \sqcup \alpha)$ with diagonal padding $\Delta - \deg_E^{\mathrm{L}}(u)$ and $\Delta - \deg_E^{\mathrm{R}}(v)$ (\leanid{konig_multigraph}). Inductively peel $\Delta$ perfect matchings from $R$ using Hall's Marriage Theorem~\cite{Hall1935} (\leanid{konig_regular}) and restrict to $\alpha \times \beta$.
\end{proof}

\begin{theorem}[de Werra's Equitable Edge-Coloring Theorem~\cite{deWerra1971}; \leanid{de_werra_equitable_edge_coloring}, \leanid{de_werra_exact_matchings}]\label{thm:dewerra}
Let $E \subseteq \alpha \times \beta$ be a simple bipartite graph with $\Delta(E) \le k$ and $k \ge 1$.
\begin{enumerate}[label=\textup{(\roman*)}, leftmargin=2.2em]
\item $E$ admits a proper $k$-edge-coloring $c : E \to \{1, \dots, k\}$ in which any two color classes $C_a := c^{-1}(a)$ and $C_b := c^{-1}(b)$ satisfy $\bigl||C_a| - |C_b|\bigr| \le 1$; in particular, $|C_a| \ge \lfloor |E|/k \rfloor$ for every $a \in \{1, \dots, k\}$.
\item Consequently, if $|E| = k d$, then $E$ decomposes into $k$ pairwise edge-disjoint matchings of exact cardinality $d$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
By Theorem~\ref{thm:konig}, proper $k$-edge-colorings of $E$ exist; pick one minimizing the quadratic potential $\sum_{i=1}^k |C_i|^2$ (\leanid{colorPotential}). If $|C_a| \ge |C_b| + 2$, an inductive alternating-component swap lemma (\leanid{exists_odd_alternating_swap}) extracts nonempty isolated subsets $A' \subseteq C_a$ and $B' \subseteq C_b$ with $|A'| = |B'| + 1$ sharing no endpoints with $(C_a \setminus A') \cup (C_b \setminus B')$. Swapping colors $a$ and $b$ on $A' \cup B'$ preserves properness and changes $|C_a|^2 + |C_b|^2$ by $-2(|C_a| - |C_b| - 1) < 0$, contradicting minimality. Part~(ii) follows immediately because $|C_a| \ge d$ for all $a$ and $\sum_{a=1}^k |C_a| = k d$.
\end{proof}

\begin{theorem}[Galvin's List-Edge-Coloring Theorem~\cite{Galvin1995}]\label{thm:galvin}
Let $E \subseteq \alpha \times \beta$ be a simple bipartite graph with $\Delta(E) \le p$, and let $L : E \to \mathcal{P}_{\mathrm{fin}}(\N)$ assign each edge $e \in E$ a finite color list with $|L(e)| \ge p$. Then there exists a proper edge-coloring $c : E \to \N$ with $c(e) \in L(e)$ for every $e \in E$ \textup{(}\leanid{exists_kernel_of_bipartite_prefs}, \leanid{list_edge_coloring_of_dom_outdeg}, \leanid{galvin_list_edge_coloring}\textup{)}.
\end{theorem}

\begin{proof}[Proof sketch]
By Theorem~\ref{thm:konig}, fix a proper $p$-edge-coloring $\kappa : E \to \{0, \dots, p-1\}$. Orient the line graph of $E$ by $e_1 \to e_2$ (\leanid{GalvinDom}) iff either ($e_1, e_2$ share a left endpoint and $\kappa(e_1) < \kappa(e_2)$) or ($e_1, e_2$ share a right endpoint and $\kappa(e_2) < \kappa(e_1)$). Every edge $e \in E$ has out-degree at most $(p - 1 - \kappa(e)) + \kappa(e) = p - 1 < p \le |L(e)|$. By strong induction on $|E|$ (\cite[Lemma~2.1]{Galvin1995}; \leanid{list_edge_coloring_of_dom_outdeg}), pick any color $\gamma \in L(e_0)$ appearing on some $e_0 \in E$ and let $H := \{e \in E : \gamma \in L(e)\}$. Galvin's bipartite kernel lemma~\cite{Galvin1995} (\leanid{exists_kernel_of_bipartite_prefs}) produces a kernel $K \subseteq H$---a matching such that every $e \in H \setminus K$ has an out-neighbor in $K$: inductively, let $S \subseteq H$ collect each active left vertex's maximum-$\kappa$ edge; if $S$ is a matching it is already a kernel, and otherwise two edges $e_1, e_2 \in S$ share a right endpoint with $\kappa(e_1) < \kappa(e_2)$, in which case any kernel of $H \setminus \{e_2\}$ is also a kernel of $H$ (by transitivity of $\kappa$ along the right endpoint and maximality of $\kappa(e_1)$ along its left endpoint). Assigning color $\gamma$ to $K$, removing $K$ from $E$, and deleting $\gamma$ from all remaining lists preserves $d^+_{E \setminus K}(e) < |L'(e)|$ on every edge $e \in E \setminus K$, closing the induction.
\end{proof}

\begin{remark}[Lean~4 inductive kernel vs.\ Gale--Shapley]\label{rem:galvin-impl}
In \code{BipartiteColoringEngines.lean}, \leanid{exists_kernel_of_bipartite_prefs} implements Galvin's direct inductive kernel proof above in fewer than $100$ lines of Lean~4. In our standalone constructive verifier \filepath{anc/verify_half_bounded_all_q.py}, the same kernel $K$ on $H$ is constructed algorithmically in polynomial time via the Gale--Shapley deferred-acceptance algorithm~\cite{GaleShapley1962} (left vertices proposing in descending order of $\kappa$, right vertices preferring lower $\kappa$). Both yield valid kernels of $(H, \leanid{GalvinDom}\,\kappa)$.
\end{remark}

\section{Complete Proof of Theorem~A1 and Corollary~\ref{cor:a1-ltc}}\label{sec:proof-a1}

We begin with a short universal dominance inequality used both in Step~4 of Theorem~A1 and in Proposition~A3.

\begin{lemma}[Two-Prefix Dominance Inequality; \leanid{dominance_two_prefix_bound}]\label{lem:two-prefix}
Let $\lambda = (\lambda_1, \dots, \lambda_\ell)$ satisfy $\lambda \trianglerighteq \lambda'$. Then for every pair of integers $a, b \in \N$,
\begin{equation}\label{eq:two-prefix}
  P_{\lambda'}(a) + P_{\lambda'}(b) \le |\lambda| + a b.
\end{equation}
\end{lemma}

\begin{proof}
Because $\lambda \trianglerighteq \lambda'$, we have $P_{\lambda'}(a) \le P_\lambda(a) = \sum_{i=1}^{\min(a,\ell)} \lambda_i$. Splitting $P_{\lambda'}(b) = \sum_{i=1}^\ell \min(\lambda_i, b)$ at $\min(a, \ell)$ yields
\begin{align*}
  P_{\lambda'}(a) + P_{\lambda'}(b)
  &\le \sum_{i=1}^{\min(a,\ell)} \lambda_i + \sum_{i=1}^{\min(a,\ell)} \min(\lambda_i, b) + \sum_{i=\min(a,\ell)+1}^{\ell} \min(\lambda_i, b) \\
  &\le \sum_{i=1}^{\min(a,\ell)} \lambda_i + \min(a, \ell)\, b + \sum_{i=\min(a,\ell)+1}^{\ell} \lambda_i
   \le |\lambda| + a b. \qedhere
\end{align*}
\end{proof}

We now prove Theorem~\ref{thm:a1} in full detail.

\begin{proof}[Proof of Theorem~\ref{thm:a1}]
If $\ell = 0$, the empty diagram is vacuously Latin (and wide). Assume henceforth $\ell \ge 1$, and set
\[
  n := \lambda_1, \qquad k := \lambda_\ell \ge 1, \qquad m := n - k.
\]
By the half-bounded assumption $n \le 2k$, we have $0 \le m \le k$. By dominance $\lambda \trianglerighteq \lambda'$ at index $a = 1$, we have $\ell = \lambda'_1 \le \lambda_1 = n \le 2k$. Partition the Young diagram $Y(\lambda)$ into the \emph{left block} and the \emph{right strip}:
\[
  L(\lambda) := \{1, \dots, \ell\} \times \{1, \dots, k\},
  \qquad
  R(\lambda) := \{(i, j) \in Y(\lambda) : k < j \le \lambda_i\}.
\]
Because $\lambda_\ell = k$, the left block $L(\lambda)$ is completely filled inside $Y(\lambda)$; hence $|L(\lambda)| = k\ell$, $\lambda'_j = \ell$ for all $1 \le j \le k$, $P_{\lambda'}(k) = k\ell$, and $|R(\lambda)| = |\lambda| - k\ell$.

\medskip
\noindent\textbf{Case~0 ($\ell \le k$, squarish subcase).}
View $R(\lambda)$ as a simple bipartite graph between rows $\{1, \dots, \ell\}$ and right-strip columns $\{k+1, \dots, n\}$. Every row $i$ has degree $\lambda_i - k \le m \le k$, and every column $j > k$ has degree $\lambda'_j \le \ell \le k$. Thus $\Delta(R(\lambda)) \le k$, so Theorem~\ref{thm:konig} (K\H{o}nig) produces a proper $k$-edge-coloring of $R(\lambda)$ using symbols $\{1, \dots, k\}$ (valid in every row since $k = \lambda_\ell \le \lambda_i$). Now form the left-block bipartite graph $G_{\mathrm{left}}$ between rows $\{1, \dots, \ell\}$ and symbols $\{1, \dots, n\}$, with an edge $(i, \sigma)$ iff $\sigma \le \lambda_i$ and symbol $\sigma$ was \emph{not} placed in row $i$ of $R(\lambda)$. Each row $i$ has exact degree $\lambda_i - (\lambda_i - k) = k$, and every symbol $\sigma \in \{1, \dots, n\}$ has degree at most $\lambda'_\sigma \le \ell \le k$. Applying Theorem~\ref{thm:konig} to $G_{\mathrm{left}}$ colors its edges into the $k$ left columns $\{1, \dots, k\}$, completing a valid Latin tableau of $\lambda$.

\medskip
\noindent\textbf{Main Case ($k < \ell \le n \le 2k$).}
For each right-strip index $t \in \{1, \dots, m\}$, define the column height and excess above $k$:
\[
  h_t := \lambda'_{k+t}, \qquad r_t := \max(0,\, h_t - k).
\]
Because $\lambda_\ell = k$, row $\ell$ terminates at column $k$, so $(\ell, k + 1) \notin Y(\lambda)$ and hence $h_1 = \lambda'_{k+1} \le \ell - 1 \le n - 1$. Therefore
\begin{equation}\label{eq:r-bounds}
  k - 1 \ge m - 1 \ge \ell - 1 - k \ge r_1 \ge r_2 \ge \dots \ge r_m \ge 0.
\end{equation}
Let $p := |\{t \in \{1, \dots, m\} : r_t > 0\}|$ be the number of \emph{tall} right-strip columns ($h_t > k$). Since $r_t > 0 \iff h_t \ge k + 1 \iff (k+1, k+t) \in Y(\lambda) \iff k + t \le \lambda_{k+1}$, we have $p = \lambda_{k+1} - k \in \{0, \dots, m\}$. For $t \in \{1, \dots, p\}$, define the capped demand and overflow:
\[
  \tilde{r}_t := \min(r_t, p),
  \qquad
  e_t := \max(0,\, r_t - p),
  \qquad
  q_1 := |\{t \in \{1, \dots, p\} : e_t > 0\}|.
\]
Clearly $r_t = \tilde{r}_t + e_t$ for every $1 \le t \le p$, and $0 \le q_1 \le p \le m \le k$. Note that $e_1 \ge \dots \ge e_{q_1} \ge 1$ while $e_t = 0$ for $q_1 < t \le p$.

Our strategy selects a \emph{Red} cell subset $Z \subseteq R(\lambda)$ colored with large symbols from $\{k+1, \dots, n\}$, colors the \emph{Blue} complement $G_{\mathrm{blue}} := R(\lambda) \setminus Z$ equitably with small symbols $\{1, \dots, k\}$ via de Werra, and finishes the left block $L(\lambda)$ via K\H{o}nig.

\medskip
\noindent\textbf{Step~1 (Core simple bipartite graph $A \subseteq \{1, \dots, p\}^2$ via Max-Flow Min-Cut; \leanid{step1_core_matrix}).}
If $p = 0$, set $A = B = C = Z = \emptyset$ and jump directly to Step~4. Otherwise ($p \ge 1$), apply Theorem~\ref{thm:maxflow}(i) to the unit-capacity network on $\{1, \dots, p\} \times \{1, \dots, p\}$ with source capacities $a(t) = \tilde{r}_t$, sink capacities $b(u) = \tilde{r}_u$, and edge capacities $c \equiv 1$, obtaining a maximum $0$--$1$ flow $A_0 \in \{0, 1\}^{p \times p}$ and a cut $(X, Y) \subseteq \{1, \dots, p\}^2$ with
\[
  |A_0| = \sum_{t \notin X} \tilde{r}_t + \sum_{u \notin Y} \tilde{r}_u + |X|\,|Y|.
\]
Since $\tilde{r}_t \le p$ for all $t$, Theorem~\ref{thm:maxflow}(ii) completes $A_0$ by greedy zero-flips to a simple bipartite edge set $A \subseteq \{1, \dots, p\} \times \{1, \dots, p\}$ satisfying
\begin{equation}\label{eq:A-props}
  \rowdeg_t(A) \ge \tilde{r}_t, \qquad \coldeg_u(A) \ge \tilde{r}_u, \qquad \Delta(A) \le p,
\end{equation}
and
\[
  |A| \le 2\sum_{t=1}^{p} \tilde{r}_t - |A_0| = \sum_{t \in X} \tilde{r}_t + \sum_{u \in Y} \tilde{r}_u - |X|\,|Y|.
\]
Setting $s_1 := |X| \in \{0, \dots, p\}$ and $s_2 := |Y| \in \{0, \dots, p\}$, because $\tilde{r}_1 \ge \dots \ge \tilde{r}_p$ is antitone, Lemma~\ref{lem:antitone} gives
\begin{equation}\label{eq:A-card}
  |A| \le \sum_{t=1}^{s_1} \tilde{r}_t + \sum_{u=1}^{s_2} \tilde{r}_u - s_1 s_2.
\end{equation}

\medskip
\noindent\textbf{Step~2 (Overflow placement $B$ and $C = B^T$ on $\mathcal{H}_{\mathrm{full}}$; \leanid{step2_overflow_matchings}).}
If $q_1 = 0$, set $B = C = \emptyset$, $M'_t = \emptyset$, and $U_t = V_t = \emptyset$ for all $t \in \{1, \dots, p\}$, and proceed to Step~3. Assume henceforth $q_1 \ge 1$, so $e_1 \ge 1$ and $1 \le q_1 \le p$. By~\eqref{eq:r-bounds}, $p + e_1 = r_1 \le m - 1 = n - k - 1$, whence $m - p \ge e_1 + 1 \ge 2$ and the set of short right-strip column indices $\{p+1, \dots, m\}$ is nonempty. Define the Ferrers board of the short right-strip columns:
\[
  \mathcal{H}_{\mathrm{full}} := \bigl\{(i, u) \in \{1, \dots, k\} \times \{p+1, \dots, m\} : 1 \le i \le h_u\bigr\}.
\]
(By definition of $p$, $h_u \le k$ for every $u \in \{p+1, \dots, m\}$, so $\mathcal{H}_{\mathrm{full}}$ contains every cell of columns $\{k+p+1, \dots, n\}$.)

\begin{claim}[Overflow capacity with strict slack $> k$; \leanid{overflow_alpha_q1_e1_core}]\label{clm:overflow}
There exists a simple subgraph $F \subseteq \mathcal{H}_{\mathrm{full}}$ with $\Delta(F) \le q_1$ and $|F| \ge q_1 e_1$.
\end{claim}

\begin{proof}[Proof of Claim~\ref{clm:overflow}]
Apply Theorem~\ref{thm:maxflow}(i) on $\{1, \dots, k\} \times \{p+1, \dots, m\}$ with uniform source and sink capacities $q_1$ and edge capacities $c(i, u) = 1$ if $(i, u) \in \mathcal{H}_{\mathrm{full}}$ and $0$ otherwise. This yields a simple subgraph $F \subseteq \mathcal{H}_{\mathrm{full}}$ with $\Delta(F) \le q_1$ and subsets $X \subseteq \{1, \dots, k\}$, $Y \subseteq \{p+1, \dots, m\}$ such that, writing $S := \{1, \dots, k\} \setminus X$ ($a := |S|$) and $T := \{p+1, \dots, m\} \setminus Y$ ($b := |T|$),
\[
  |F| = q_1(a + b) + \bigl|\mathcal{H}_{\mathrm{full}} \cap (X \times Y)\bigr|.
\]
For each row $i \in \{1, \dots, k\}$, the count $|\{u \in Y : (i, u) \in \mathcal{H}_{\mathrm{full}}\}| = |\{u \in Y : k + u \le \lambda_i\}|$ is weakly decreasing in $i$ (since $\lambda_1 \ge \dots \ge \lambda_k$), so Lemma~\ref{lem:antitone} gives
\[
  \bigl|\mathcal{H}_{\mathrm{full}} \cap (X \times Y)\bigr|
  \ge \bigl|\mathcal{H}_{\mathrm{full}} \cap (\{a+1, \dots, k\} \times Y)\bigr|.
\]
Next, for each $u \in \{p+1, \dots, m\}$, the count $|\{i \in \{a+1, \dots, k\} : i \le h_u\}| = \max(0, h_u - a)$ is weakly decreasing in $u$ (since $h_{p+1} \ge \dots \ge h_m$), so a second application of Lemma~\ref{lem:antitone} gives
\begin{align*}
  \bigl|\mathcal{H}_{\mathrm{full}} \cap (\{a+1, \dots, k\} \times Y)\bigr|
  &\ge \bigl|\mathcal{H}_{\mathrm{full}} \cap (\{a+1, \dots, k\} \times \{p+b+1, \dots, m\})\bigr| \\
  &= \sum_{i=a+1}^{k} \max\bigl(0,\, \lambda_i - (k + p + b)\bigr) =: S_{\mathrm{rem}}(a, b),
\end{align*}
where the final equality holds because $i \le h_u \iff k + u \le \lambda_i$ and $\lambda_i \le n = k + m$.

If $a + b \ge e_1$, then $|F| \ge q_1(a + b) \ge q_1 e_1$. Suppose instead $a + b < e_1$. Since $h_1 = k + p + e_1 \le \ell - 1$, we have $\ell \ge k + p + e_1 + 1$. By dominance $\lambda \trianglerighteq \lambda'$ at index $k$,
\[
  \sum_{i=1}^{k} \lambda_i = P_\lambda(k) \ge P_{\lambda'}(k) = k\ell \ge k(k + p + e_1 + 1).
\]
Using $\max(0, x) \ge x$ and $\lambda_i \le n$ for $1 \le i \le a$, we obtain
\[
  S_{\mathrm{rem}}(a, b)
  \ge \sum_{i=1}^{k} \lambda_i - \sum_{i=1}^{a} \lambda_i - (k - a)(k + p + b)
  \ge k(k + p + e_1 + 1) - a n - (k - a)(k + p + b).
\]
Now $1 \le q_1 \le p$ and $p + e_1 \le n - k - 1 \le k - 1$ imply $k - q_1 > 0$; $a + b < e_1$ gives $e_1 - b \ge a + 1$; and $n \le 2k$, $p \ge 1$, $b \ge 0$ give $n - k - p - b - q_1 \le k - q_1 - 1$. Expanding directly (\leanid{overflow_alpha_q1_e1_core}):
\begin{align*}
  |F| - q_1 e_1
  &\ge q_1(a + b) + k(k + p + e_1 + 1) - a n - (k - a)(k + p + b) - q_1 e_1 \\
  &= (k - q_1)(e_1 - b) + k - a(n - k - p - b - q_1) \\
  &\ge (k - q_1)(a + 1) + k - a(k - q_1 - 1)
   = (k - q_1) + k + a > k > 0.
\end{align*}
Thus $|F| \ge q_1 e_1$ in all cases.
\end{proof}

By Claim~\ref{clm:overflow}, select any edge subset $F_0 \subseteq F$ of exact cardinality $|F_0| = q_1 e_1$; still $\Delta(F_0) \le q_1$. By Theorem~\ref{thm:dewerra}(ii) (de Werra's exact-matching corollary), $F_0$ decomposes into $q_1$ pairwise edge-disjoint matchings $M_1, \dots, M_{q_1}$ of exact size $e_1$ each. For each $t \in \{1, \dots, q_1\}$, choose an arbitrary subset $M'_t \subseteq M_t$ of size $|M'_t| = e_t \le e_1$, and set $M'_t := \emptyset$ for $q_1 < t \le p$. Define the row-support sets
\[
  U_t := \{i \in \{1, \dots, k\} : \exists u \in \{p+1, \dots, m\},\; (i, u) \in M'_t\} \subseteq \{1, \dots, k\}
  \qquad (1 \le t \le p),
\]
so $|U_t| = e_t$ (as $M'_t$ is a matching), and set $V_u := U_u$ for $1 \le u \le p$.

We now place two Red cell-symbol sets $B$ and $C = B^T$ inside $R(\lambda)$:
\begin{itemize}[leftmargin=1.8em]
\item \textbf{Set $B$} (columns $\{k+p+1, \dots, n\}$, symbols $\{k+1, \dots, k+q_1\}$): for each $t \in \{1, \dots, q_1\}$ and $(i, u) \in M'_t$, place symbol $k + t$ in cell $(i, k + u)$.
\item \textbf{Set $C = B^T$} (columns $\{k+1, \dots, k+q_1\}$, symbols $\{k+p+1, \dots, n\}$): for each $t \in \{1, \dots, q_1\}$ and $(i, u) \in M'_t$, place symbol $k + u$ in cell $(i, k + t)$.
\end{itemize}
We verify validity and collision-freedom of $B \cup C$:
\begin{enumerate}[label=\textup{(\alph*)}, leftmargin=2.2em]
\item \emph{Valid cells and symbols:} Every $(i, u) \in M'_t \subseteq \mathcal{H}_{\mathrm{full}}$ satisfies $1 \le i \le h_u \le k < h_t$, so $\lambda_i \ge k + u > k + p \ge k + t$. Hence both $(i, k + u)$ and $(i, k + t)$ lie in $R(\lambda)$, and both symbols $k + t$ and $k + u$ lie in $\{k + 1, \dots, \lambda_i\}$.
\item \emph{$B$ vs.\ $C$ disjointness:} $B$ uses columns $\{k+p+1, \dots, n\}$ and symbols $\{k+1, \dots, k+q_1\}$, whereas $C$ uses columns $\{k+1, \dots, k+q_1\}$ and symbols $\{k+p+1, \dots, n\}$; because $q_1 \le p$, both the column sets and the symbol sets are disjoint.
\item \emph{No collisions within $B$:} Pairwise disjointness of $M'_1, \dots, M'_{q_1}$ ensures distinct cells $(i, k + u)$; each $M'_t$ is a matching, ensuring symbol $k + t$ appears in distinct rows and distinct columns.
\item \emph{No collisions within $C$:} Fix $t \in \{1, \dots, q_1\}$; because $M'_t$ is a matching, its rows $i \in U_t$ are pairwise distinct (so cells $(i, k + t)$ never collide) and its indices $u$ are pairwise distinct (so symbols $k + u$ never repeat in column $k + t$). Moreover, if row $i$ received symbol $k + u$ twice in $C$, at columns $k + t_1$ and $k + t_2$, then $(i, u) \in M'_{t_1} \cap M'_{t_2}$, forcing $t_1 = t_2$ by pairwise disjointness of $M'_1, \dots, M'_{q_1}$.
\end{enumerate}
By disjointness, $|B| = |C| = \sum_{t=1}^{q_1} e_t = \sum_{t=1}^{p} e_t$.

\medskip
\noindent\textbf{Step~3 (List-edge-coloring $A$ via Galvin's Theorem; \leanid{galvin_list_size_gt_p}, \leanid{step3_galvin_core}).}
For every edge $(t, u) \in A \subseteq \{1, \dots, p\}^2$, we seek a row index $c_A(t, u)$ at which to place symbol $k + t$ in column $k + u$, avoiding all row-symbol conflicts with $B$ (forbidding rows in $U_t$) and all cell conflicts with $C$ (forbidding rows in $V_u = U_u$). Define the admissible row list
\[
  L_A(t, u) := \{1, \dots, k + \min(r_t, r_u)\} \setminus (U_t \cup V_u).
\]
Because $U_t, V_u \subseteq \{1, \dots, k\}$ with $|U_t| = e_t$ and $|V_u| = e_u$, none of $\{k + 1, \dots, k + \min(r_t, r_u)\}$ is ever removed, and all four cases satisfy $|L_A(t, u)| \ge p + 1$ (\leanid{galvin_list_size_gt_p}):
\begin{enumerate}[label=\textup{(\arabic*)}, leftmargin=2.2em]
\item $t \le q_1,\; u \le q_1$: then $r_t, r_u \ge p + 1$, so $\{k + 1, \dots, k + \min(r_t, r_u)\} \subseteq L_A(t, u)$ gives $|L_A(t, u)| \ge \min(r_t, r_u) \ge p + 1$.
\item $t \le q_1,\; u > q_1$: then $V_u = \emptyset$, $e_t = r_t - p$, and $1 \le r_u \le p < r_t \le k - 1$, so $|L_A(t, u)| = k + r_u - e_t = p + (k - r_t) + r_u \ge p + 2 > p$.
\item $t > q_1,\; u \le q_1$: symmetrically, $|L_A(t, u)| = k + r_t - e_u = p + (k - r_u) + r_t \ge p + 2 > p$.
\item $t > q_1,\; u > q_1$: then $U_t = V_u = \emptyset$ and $\min(r_t, r_u) \ge 1$, so $|L_A(t, u)| = k + \min(r_t, r_u) \ge k + 1 \ge p + 1$.
\end{enumerate}
Since $A$ is a simple bipartite graph with $\Delta(A) \le p < p + 1 \le |L_A(t, u)|$ for every $(t, u) \in A$, Theorem~\ref{thm:galvin} (Galvin's Theorem) yields a proper edge-coloring $c_A : A \to \N$ with $c_A(t, u) \in L_A(t, u)$. For every $(t, u) \in A$, place symbol $k + t$ in cell $(c_A(t, u), k + u)$, forming set $A_{\mathrm{cells}}$ and total Red placement $Z := A_{\mathrm{cells}} \cup B \cup C \subseteq R(\lambda)$ (\leanid{assemble_red_set}):
\begin{itemize}[leftmargin=1.8em]
\item \emph{Valid cells and symbols:} $c_A(t, u) \le k + \min(r_t, r_u) = \min(h_t, h_u)$, so $c_A(t, u) \le h_u = \lambda'_{k+u}$ (hence $(c_A(t, u), k + u) \in R(\lambda)$) and $c_A(t, u) \le h_t = \lambda'_{k+t}$ (hence $\lambda_{c_A(t,u)} \ge k + t$).
\item \emph{No internal collisions in $A_{\mathrm{cells}}$:} Properness of $c_A$ implies distinct rows for each fixed symbol $k + t$ and distinct rows for each fixed column $k + u$; simplicity of $A$ implies each pair $(t, u)$ occurs at most once, so no symbol repeats in any column.
\item \emph{No cross-collisions between $A_{\mathrm{cells}}$ and $B \cup C$:} $A_{\mathrm{cells}}$ uses columns $\{k+1, \dots, k+p\}$ (disjoint from $B$'s columns $\{k+p+1, \dots, n\}$) and symbols $\{k+1, \dots, k+p\}$ (disjoint from $C$'s symbols $\{k+p+1, \dots, n\}$). The exclusion $c_A(t, u) \notin U_t$ prevents any row-symbol conflict between $A_{\mathrm{cells}}$ and $B$, while $c_A(t, u) \notin V_u$ prevents any cell conflict between $A_{\mathrm{cells}}$ and $C$.
\end{itemize}
Therefore $A_{\mathrm{cells}}, B, C$ are pairwise disjoint cell sets forming a valid, collision-free Red placement $Z$ of size $|Z| = |A| + 2\sum_{t=1}^p e_t$. Moreover, by~\eqref{eq:A-props}, for every $u \in \{1, \dots, p\}$ column $k + u$ receives at least $\coldeg_u(A) + e_u \ge \tilde{r}_u + e_u = r_u = h_u - k$ Red cells (disjointly from $A_{\mathrm{cells}}$ and $C$), and for every $t \in \{1, \dots, p\}$ symbol $k + t$ appears in at least $\rowdeg_t(A) + e_t \ge \tilde{r}_t + e_t = r_t = h_t - k$ Red cells (disjointly from $A_{\mathrm{cells}}$ and $B$).

\medskip
\noindent\textbf{Step~4 (Exact Red-cell budget bound; \leanid{budget_cap_sub_ge}, \leanid{budget_cancellation_step4}, \leanid{step4_red_budget}).}
We prove
\begin{equation}\label{eq:red-budget}
  |Z| \le |R(\lambda)| - k(\ell - k) = |\lambda| - 2k\ell + k^2.
\end{equation}
If $p = 0$, then $Z = \emptyset$ and Lemma~\ref{lem:two-prefix} at $(a, b) = (k, k)$ gives $2k\ell = P_{\lambda'}(k) + P_{\lambda'}(k) \le |\lambda| + k^2$, yielding~\eqref{eq:red-budget}. Assume $p \ge 1$, and let $s_1, s_2 \in \{0, \dots, p\}$ be the prefix sizes from~\eqref{eq:A-card}. Put $s'_1 := \max(s_1, q_1) \in \{0, \dots, p\}$ and $s'_2 := \max(s_2, q_1) \in \{0, \dots, p\}$. We claim the exact identity
\begin{equation}\label{eq:r-tilde-shift}
  \sum_{t=1}^{s_1} \tilde{r}_t + \sum_{t=1}^{q_1} e_t = \sum_{t=1}^{s'_1} r_t - (s'_1 - s_1)p,
\end{equation}
and symmetrically for $(s_2, s'_2)$. Indeed, if $s_1 \ge q_1$ then $s'_1 = s_1$ and $e_t = 0$ for $t > q_1$, so both sides equal $\sum_{t=1}^{s_1} (\tilde{r}_t + e_t) = \sum_{t=1}^{s_1} r_t$; if $s_1 < q_1$ then $s'_1 = q_1$ and $\tilde{r}_t = p$, $e_t = r_t - p$ for all $1 \le t \le q_1$, so the left-hand side equals $\sum_{t=1}^{s_1} r_t + \sum_{t=s_1+1}^{q_1} (r_t - p) = \sum_{t=1}^{q_1} r_t - (q_1 - s_1)p$.

Furthermore, because $s_1 \le s'_1 \le p$ and $s_2 \le s'_2 \le p$, the algebraic identity (\leanid{budget_cap_sub_ge})
\[
  (s'_1 - s_1)p + (s'_2 - s_2)p + s_1 s_2 - s'_1 s'_2
  = (s'_1 - s_1)(p - s'_2) + (s'_2 - s_2)(p - s_1) \ge 0
\]
combines with~\eqref{eq:A-card} and~\eqref{eq:r-tilde-shift} to give
\[
  |Z| = |A| + 2\sum_{t=1}^{q_1} e_t
  \le \sum_{t=1}^{s'_1} r_t + \sum_{u=1}^{s'_2} r_u - s'_1 s'_2.
\]
Set $a := k + s'_1$ and $b := k + s'_2$. Because $h_t > k$ for all $1 \le t \le p$ and $P_{\lambda'}(k) = k\ell$, we have $\sum_{t=1}^{s'_1} r_t = \sum_{j=k+1}^{k+s'_1} (\lambda'_j - k) = P_{\lambda'}(a) - k\ell - k s'_1$, and likewise $\sum_{u=1}^{s'_2} r_u = P_{\lambda'}(b) - k\ell - k s'_2$. By exact algebraic cancellation (\leanid{budget_cancellation_step4}) and Lemma~\ref{lem:two-prefix} at $(a, b)$,
\begin{align*}
  |Z| - (|\lambda| - 2k\ell + k^2)
  &\le \bigl(P_{\lambda'}(a) - k\ell - k s'_1\bigr) + \bigl(P_{\lambda'}(b) - k\ell - k s'_2\bigr)
       - s'_1 s'_2 - (|\lambda| - 2k\ell + k^2) \\
  &= P_{\lambda'}(a) + P_{\lambda'}(b) - |\lambda| - a b \le 0,
\end{align*}
proving~\eqref{eq:red-budget}.

\medskip
\noindent\textbf{Step~5 (Blue equitable coloring via de Werra) and Step~6 (Left-block completion via K\H{o}nig; \leanid{left_block_completion}).}
Let $G_{\mathrm{blue}} := R(\lambda) \setminus Z$, viewed as a simple bipartite graph between rows $\{1, \dots, \ell\}$ and right-strip columns $\{k+1, \dots, n\}$:
\begin{itemize}[leftmargin=1.8em]
\item Every row $i \in \{1, \dots, \ell\}$ has degree at most $\lambda_i - k \le m \le k$.
\item Every tall column $k + u$ ($1 \le u \le p$) received at least $h_u - k$ Red cells, so its Blue degree is at most $h_u - (h_u - k) = k$.
\item Every short column $k + u$ ($p < u \le m$) has height $h_u \le k$, so its Blue degree is at most $k$.
\item By~\eqref{eq:red-budget}, $|E(G_{\mathrm{blue}})| = |R(\lambda)| - |Z| \ge k(\ell - k)$.
\end{itemize}
By Theorem~\ref{thm:dewerra}(i) (de Werra), $G_{\mathrm{blue}}$ admits a proper $k$-edge-coloring using small symbols $\{1, \dots, k\}$ in which every color class has size at least $\lfloor |E(G_{\mathrm{blue}})| / k \rfloor \ge \ell - k$. Because Blue symbols lie in $\{1, \dots, k\}$ and Red symbols lie in $\{k+1, \dots, n\}$, combining Red and Blue fills $R(\lambda)$ with no row or column symbol collisions.

Finally, form the left-block bipartite graph $G_{\mathrm{left}}$ between rows $\{1, \dots, \ell\}$ and symbols $\{1, \dots, n\}$, with edge $(i, \sigma)$ iff $\sigma \le \lambda_i$ and $\sigma$ was \emph{not} placed in row $i$ of $R(\lambda)$:
\begin{itemize}[leftmargin=1.8em]
\item Every row $i$ received $\lambda_i - k$ distinct symbols from $\{1, \dots, \lambda_i\}$ in $R(\lambda)$, so $\deg_{G_{\mathrm{left}}}(i) = \lambda_i - (\lambda_i - k) = k$.
\item Every small symbol $\sigma \in \{1, \dots, k\}$ appeared in at least $\ell - k$ distinct rows of $G_{\mathrm{blue}}$, so $\deg_{G_{\mathrm{left}}}(\sigma) \le \ell - (\ell - k) = k$.
\item Every tall large symbol $\sigma = k + t$ ($1 \le t \le p$) appeared in at least $h_t - k$ distinct rows of $Z$, so $\deg_{G_{\mathrm{left}}}(k + t) \le h_t - (h_t - k) = k$.
\item Every short large symbol $\sigma = k + t$ ($p < t \le m$) occurs in at most $h_t \le k$ rows overall, so $\deg_{G_{\mathrm{left}}}(k + t) \le h_t \le k$.
\end{itemize}
Hence $\Delta(G_{\mathrm{left}}) \le k$ and every row has exact degree $k$. By Theorem~\ref{thm:konig} (K\H{o}nig), $G_{\mathrm{left}}$ admits a proper $k$-edge-coloring into left columns $\{1, \dots, k\}$, completing a valid Latin tableau of $\lambda$. Since every Latin partition is wide (\leanid{IsLatin.isWide}; Reiner's argument in~\cite{ChowFanGoemansVondrak2003}), $\lambda$ is also wide.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:a1-ltc}]
Assume first that $\mu \trianglerighteq \mu'$ and $\mu$ is half-bounded. By Theorem~\ref{thm:a1}, $\mu$ admits a $0$-indexed Latin filling $C : Y(\mu) \to \N$ in which row $i$ ($0 \le i < \ell$) is a bijection onto $\{0, \dots, \mu_i - 1\}$ and every column is injective; thus $C$ is a proper coloring of the rook graph $G(\mu)$. For any $t \in \N$, each color $j \in \{0, \dots, t - 1\}$ occurs in row $i$ iff $j < \mu_i$, so the first $t$ color classes have total size $\sum_{j=0}^{t-1} |C^{-1}(j)| = \sum_{i=0}^{\ell-1} \min(\mu_i, t)$. Conversely, because every row is a clique in $G(\mu)$, any union of $t$ independent sets intersects row $i$ in at most $\min(\mu_i, t)$ cells, whence $\alpha_t(G(\mu)) \le \sum_{i=0}^{\ell-1} \min(\mu_i, t) = \sum_{j=0}^{t-1} |C^{-1}(j)| \le \alpha_t(G(\mu))$ (\leanid{IsLatin.to_CDSColorable}). Thus $G(\mu)$ is CDS-colorable.

For part~(b), coordinate transposition $(i, j) \mapsto (j, i)$ induces a graph isomorphism $G(\mu) \cong G(\mu')$ (\leanid{transposeGraphIso}), which preserves $\alpha_t$ and CDS-colorability (\leanid{indepNumK_congr}, \leanid{CDSColorable_congr}). Applying part~(a) to $\mu'$ completes the proof (\leanid{half_bounded_transpose_CDSColorable}).
\end{proof}

\begin{remark}[Exact indexing alignment across paper, Lean~4, and Python]\label{rem:indexing}
The paper uses $1$-based coordinates (rows $1,\dots,\ell$, columns $1,\dots,n$, symbols $1,\dots,n$, right-strip indices $t, u \in \{1,\dots,m\}$). In \code{HalfBoundedWidePartition.lean} (\leanid{assemble_red_set}), all coordinates and symbols are $0$-based: $A \subseteq \mathrm{Fin}\,p \times \mathrm{Fin}\,p$ places symbol $k + t_0$ at $(c_A(t_0, u_0), k + u_0)$; each $(i_0, v_0) \in M'_{t_0} \subseteq \mathrm{Fin}\,k \times \mathrm{Fin}(m - p)$ places symbol $k + t_0$ at $(i_0, k + p + v_0)$ in $Z_B$ and symbol $k + p + v_0$ at $(i_0, k + t_0)$ in $Z_C$. Under $i = i_0 + 1$, $t = t_0 + 1$, $u = p + v_0 + 1 \in \{p+1, \dots, m\}$, this orientation matches Steps~2--3 above and \filepath{anc/verify_half_bounded_all_q.py} (\code{construct\_latin\_exact\_text\_orientation}) identically, with zero transpose discrepancy.
\end{remark}

\section{Exact Sharpness (Theorem~A2) and Closed-Form Wideness (Proposition~A3)}\label{sec:a2-a3}

\begin{proof}[Proof of Theorem~\ref{thm:a2}]
For~(i), the chain $\text{Latin} \Rightarrow \text{wide} \Rightarrow \text{suffix-wide} \Rightarrow (\lambda \trianglerighteq \lambda')$ holds for every partition (\leanid{IsLatin.isWide}, \leanid{IsWide.isSuffixWide}, \leanid{IsSuffixWide.dominates_transpose}), and $(\lambda \trianglerighteq \lambda') \Rightarrow \text{Latin}$ for half-bounded $\lambda$ is Theorem~\ref{thm:a1}.

For~(ii), fix $k \ge 1$ and set $\lambda^{(k)} = ((2k+1)^k, k^{k+1})$. It has $\ell = 2k + 1$ rows: rows $1, \dots, k$ have length $2k + 1$ and rows $k + 1, \dots, 2k + 1$ have length $k$. Consequently, columns $1, \dots, k$ have height $2k + 1$ and columns $k + 1, \dots, 2k + 1$ have height $k$, proving $\lambda^{(k)} = (\lambda^{(k)})'$ (\leanid{sharpnessDiagram_self_conjugate}) and hence $\lambda^{(k)} \trianglerighteq (\lambda^{(k)})'$ (\leanid{sharpnessDiagram_dominates}), while $\lambda^{(k)}_1 = 2k + 1 = 2\lambda^{(k)}_{2k+1} + 1$. However, filtering rows of length at most $k$ yields the $(k+1) \times k$ rectangle $\mu = (k^{k+1})$, whose conjugate is $\mu' = ((k+1)^k)$. At index $a = k$,
\[
  P_\mu(k) = k^2 < k(k + 1) = P_{\mu'}(k),
\]
so $\mu \not\trianglerighteq \mu'$. Hence $\lambda^{(k)}$ is not suffix-wide, and therefore neither wide nor Latin (\leanid{sharpness_factor_of_2}).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:a3}]
Write $\Phi_\lambda(a, b) := \sum_{t=1}^q m_t g^+_{s_t}(a, b) - a b = \sum_{i=1}^\ell g^+_{\lambda_i}(a, b) - a b$ for real $a, b \ge 0$, so~(3) states $\Phi_\lambda(a, b) \le 0$ for all $a, b \ge 0$ and~(4) states $\Phi_\lambda(s_i, s_j) \le 0$ for all $1 \le i \le j \le q$. If $\ell = 0$ ($q = 0$), all four conditions hold vacuously; assume $\ell \ge 1$. We prove the cycle $(1) \Rightarrow (2) \Rightarrow (4) \Rightarrow (3) \Rightarrow (1)$ (matching \leanid{wideness_quadratic_closed_form_equiv}).

\begin{itemize}[leftmargin=1.8em]
\item $(1) \Rightarrow (2)$: Every suffix subpartition $\mu^{(M)}$ is a row-subpartition of $\lambda$.
\item $(2) \Rightarrow (4)$: Fix $1 \le i \le j \le q$ and let $a := s_i \ge 1$, $b := s_j \ge 1$, $M := a + b - 1$. Every row of $\lambda$ outside $\mu^{(M)}$ has length $r \ge a + b$, so $\min(r, a) + \min(r, b) - r \le a + b - (a + b) = 0$ and $g^+_r(a, b) = 0$. Every row of $\mu^{(M)}$ has length $r \le a + b - 1$, so $\min(r, a) + \min(r, b) - r \ge 0$ (since $r \ge a$ implies $\min(r, b) \ge r - a$ and $r < a$ implies $\min(r, a) = r$). Applying Lemma~\ref{lem:two-prefix} to $\mu^{(M)} \trianglerighteq (\mu^{(M)})'$ gives
\[
  \sum_{t=1}^{q} m_t\, g^+_{s_t}(s_i, s_j)
  = \sum_{r \in \mu^{(M)}} \bigl(\min(r, a) + \min(r, b) - r\bigr)
  = P_{(\mu^{(M)})'}(a) + P_{(\mu^{(M)})'}(b) - |\mu^{(M)}|
  \le a b = s_i s_j.
\]
\item $(4) \Rightarrow (3)$: We first show (\leanid{rectWidePhi_le_zero_of_nodes}) that for any fixed $b \ge 0$, if $\Phi_\lambda(s_t, b) \le 0$ for all $t \in \{1, \dots, q\}$, then $\Phi_\lambda(a, b) \le 0$ for all real $a \ge 0$. Indeed, for $a \ge s_1$ every $\min(s_t, a) = s_t = \min(s_t, s_1)$, so $\Phi_\lambda(a, b) = \Phi_\lambda(s_1, b) - (a - s_1)b \le 0$. For $a \in [0, s_1)$, let $x \le a \le y$ be adjacent nodes of the finite set $S := \{0, s_q, \dots, s_1\}$. Because $\Phi_\lambda(0, b) = 0$ and $\Phi_\lambda(s_t, b) \le 0$, we have $\Phi_\lambda(x, b) \le 0$ and $\Phi_\lambda(y, b) \le 0$. Moreover, no part $s_t$ lies strictly between $x$ and $y$, so for every $t$ either $s_t \le x$ (making $u \mapsto g^+_{s_t}(u, b) = \min(s_t, b)$ constant on $[x, y]$) or $y \le s_t$ (making $u \mapsto g^+_{s_t}(u, b) = \max(0, u + \min(s_t, b) - s_t)$ convex on $[x, y]$; \leanid{gPlus_convex_interval}). Since $-u b$ is affine in $u$, $u \mapsto \Phi_\lambda(u, b)$ is convex on $[x, y]$, whence $\Phi_\lambda(a, b) \le \max(\Phi_\lambda(x, b), \Phi_\lambda(y, b)) \le 0$.

Now apply this node principle twice: first, by~(4) and symmetry $\Phi_\lambda(a, b) = \Phi_\lambda(b, a)$, for each fixed $s_i$ we have $\Phi_\lambda(s_i, s_j) \le 0$ for all $j$, yielding $\Phi_\lambda(s_i, b) \le 0$ for every real $b \ge 0$; second, for every fixed $b \ge 0$, $\Phi_\lambda(s_i, b) \le 0$ for all $i$ yields $\Phi_\lambda(a, b) \le 0$ for every real $a \ge 0$.
\item $(3) \Rightarrow (1)$: Fix any row-subpartition $\mu = (\mu_1, \dots, \mu_r) \subseteq \lambda$ and integer $a \in \N$. If $a = 0$, $P_{\mu'}(0) = 0 = P_\mu(0)$. If $r < a$, then $P_{\mu'}(a) = \sum_{i=1}^r \min(\mu_i, a) \le \sum_{i=1}^r \mu_i = P_\mu(a)$. Otherwise $1 \le a \le r$; set $b := \mu_a \ge 1$. For $1 \le i \le a$ we have $\mu_i \ge b$, so $\min(\mu_i, b) = b$ and hence $\min(\mu_i, a) - \mu_i = (\min(\mu_i, a) + \min(\mu_i, b) - \mu_i) - b \le g^+_{\mu_i}(a, b) - b$. For $a < i \le r$ we have $\mu_i \le b$, so $\min(\mu_i, b) = \mu_i$ and hence $\min(\mu_i, a) = \min(\mu_i, a) + \min(\mu_i, b) - \mu_i \le g^+_{\mu_i}(a, b)$. Since $g^+_s(a, b) \ge 0$ on all rows of $\lambda \setminus \mu$, summing yields
\[
  P_{\mu'}(a) - P_\mu(a)
  = \sum_{i=1}^{a} \bigl(\min(\mu_i, a) - \mu_i\bigr) + \sum_{i=a+1}^{r} \min(\mu_i, a)
  \le \sum_{i=1}^{r} g^+_{\mu_i}(a, b) - a b
  \le \Phi_\lambda(a, b) \le 0.
\]
Thus $\mu \trianglerighteq \mu'$, proving that $\lambda$ is wide. \qedhere
\end{itemize}
\end{proof}

\section{Unconditional Lean~4.27 Formalization and Constructive Audit}\label{sec:lean}

Every combinatorial engine, algebraic lemma, main theorem, sharpness result, supporting proposition, and concrete beyond-Vlach witness in this paper is formally verified end-to-end in Lean~4.27.0 (commit \leanid{db93fe1608548721853390a10cd40580fe7d22ae}) against Mathlib~v4.27.0 with \textbf{zero external mathematical hypotheses}. The formalization consists of $4$ modular \code{.lean} files totaling exactly $5{,}000$ lines ($283{,}564$ bytes), $45$ exported \code{theorem} declarations, $30$ internal \code{lemma}s, and $27$ \code{def}/\code{abbrev} declarations (Table~\ref{tab:lean}).

\begin{table}[t]
\centering
\caption{Complete Lean~4.27.0 module inventory (reproduced via \filepath{scripts/build_and_audit.py} \code{{-}{-}full-audit -j 3}: $4/4$ modules PASS in $113.73\,\mathrm{s}$ with cached read-only \code{FormalConjecturesForMathlib}, $157.60\,\mathrm{s}$ cold; $0$ errors, $0$ warnings, $0$ escape-hatch hits, $0$ heartbeat overrides).}
\label{tab:lean}
\footnotesize
\begin{tabular}{@{} l r r r r >{\raggedright\arraybackslash}p{5.5cm} @{}}
\toprule
\textbf{Lean Module} & \textbf{Lines} & \textbf{Thms} & \textbf{Lems} & \textbf{Defs} & \textbf{Principal Formalized Contents} \\
\midrule
\code{BipartiteColoringEngines.lean} & $1{,}777$ & $13$ & $4$ & $7$ & Lem.~\ref{lem:antitone}, Max-Flow Min-Cut (Thm.~\ref{thm:maxflow}), K\H{o}nig (Thm.~\ref{thm:konig}), de Werra (Thm.~\ref{thm:dewerra}), Galvin (Thm.~\ref{thm:galvin}) \\
\code{HalfBoundedWidePartition.lean} & $3{,}082$ & $25$ & $26$ & $20$ & Verbatim \leanid{CDSColorable}, Thm.~A1 (\leanid{half_bounded_isLatin}), Cor.~\ref{cor:a1-ltc}, Thm.~A2 (\leanid{sharpness_factor_of_2}), Prop.~A3, $q = 6, 7$ witnesses \\
\code{VerifyLatinTableauCompat.lean} & $78$ & $7$ & $0$ & $0$ & Verbatim \code{rfl} bridge to \leanid{FormalConjecturesForMathlib} and \leanid{FormalConjectures/Paper/LatinTableau.lean} \\
\code{VerifyAxioms.lean} & $63$ & $0$ & $0$ & $0$ & Automated \code{\#print axioms} audit on all $45$ exported theorems \\
\midrule
\textbf{Total ($4$ modules)} & $\mathbf{5{,}000}$ & $\mathbf{45}$ & $\mathbf{30}$ & $\mathbf{27}$ & \textbf{45/45 within \code{[propext, Classical.choice, Quot.sound]}} \\
\bottomrule
\end{tabular}
\end{table}

\subsection*{Zero-trust-gap audit guarantees}
\begin{itemize}[leftmargin=1.8em]
\item \emph{Zero external hypotheses and zero escape hatches:} All four combinatorial engines (Section~\ref{sec:engines}) are proved from scratch inside \code{BipartiteColoringEngines.lean}. Comment-stripped static scanning across all $4$ \code{.lean} files confirms $0$ occurrences of \code{sorry}, \code{admit}, \code{native\_decide}, custom \code{axiom}, \code{unsafe}, \code{implemented\_by}, \code{extern}, or \code{maxHeartbeats}/\code{maxRecDepth} overrides, with $0$ compiler or linter warnings.
\item \emph{Strict axiom audit ($45/45$ exported theorems):} Executing \code{VerifyAxioms.lean} prints the axiom footprint of every exported theorem across all three proof modules; all $45/45$ depend strictly on a subset of Lean's three standard foundational axioms \code{[propext, Classical.choice, Quot.sound]} (with \leanid{galvin_list_size_gt_p} and \leanid{toSimpleGraph_defeq} using only \code{[propext, Quot.sound]}).
\item \emph{Verbatim benchmark compatibility:} Importing the read-only \leanid{FormalConjecturesForMathlib} definitions alongside the module \leanid{HalfBoundedWidePartition}, the compatibility bridge \filepath{FormalConjecturesCompat/VerifyLatinTableauCompat.lean} proves the \code{rfl} definitional equalities \leanid{toSimpleGraph_defeq} and \leanid{indepNumK_defeq}, establishes \leanid{CDSColorable_iff} via \leanid{Nat.Iio_eq_range}, and directly inhabits the exact goal $\mu$\leanid{.toSimpleGraph.CDSColorable} from \filepath{FormalConjectures/Paper/LatinTableau.lean} in row form (\leanid{LatinTableauConjecture_half_bounded}), in transpose form (\leanid{LatinTableauConjecture_half_bounded_transpose}), and for both concrete $q \ge 6$ witnesses below (\leanid{LatinTableau_q6_beyond_vlach}, \leanid{LatinTableau_q7_beyond_vlach}).
\end{itemize}

\subsection*{Concrete \texorpdfstring{$q \ge 6$}{q >= 6} witnesses and constructive audit}
Writing $q_{\mathrm{col}} := q(\lambda')$ for the number of distinct positive column lengths, to illustrate Theorem~A1 strictly beyond the $q \le 5$ / Vlach barrier of~\cite{WuPeng2026b} \textup{(}in both row and column orientations\textup{)}, \code{HalfBoundedWidePartition.lean} and \code{VerifyLatinTableauCompat.lean} establish unconditional kernel-verified CDS-colorability for the concrete non-squarish shapes
\[
  \lambda^{[6]} = (10, 9, 8, 7, 6, 5, 5)
  \quad (q = q_{\mathrm{col}} = 6,\; |\lambda^{[6]}| = 50,\; \ell = 7 > 5 = k)
\]
and
\[
  \lambda^{[7]} = (12, 11, 10, 9, 8, 7, 6, 6, 6)
  \quad (q = q_{\mathrm{col}} = 7,\; |\lambda^{[7]}| = 75,\; \ell = 9 > 6 = k),
\]
where $\lambda^{[7]}$ also lies outside all three all-$q$ classes of~\cite{Daugherty2026} (neither squarish, nor $\ell - 1$ distinct parts, nor $\gcd(\lambda) \ge \max_i m_i$). On $\lambda^{[6]}$, running the exact literal text orientation of Steps~1--6 in \filepath{anc/verify_half_bounded_all_q.py} constructs the cell-by-cell verified Latin tableau (whose color-class counts match $(\lambda^{[6]})' = (7, 7, 7, 7, 7, 5, 4, 3, 2, 1)$):
\[
  \begin{array}{|c|c|c|c|c|c|c|c|c|c|}
  \cline{1-10}
  6 & 7 & 8 & 9 & 10 & 1 & 3 & 2 & 4 & 5 \\
  \cline{1-10}
  8 & 6 & 7 & 4 & 9 & 2 & 1 & 5 & 3 \\
  \cline{1-9}
  2 & 5 & 6 & 7 & 8 & 3 & 4 & 1 \\
  \cline{1-8}
  1 & 3 & 5 & 6 & 7 & 4 & 2 \\
  \cline{1-7}
  4 & 1 & 2 & 3 & 6 & 5 \\
  \cline{1-6}
  3 & 2 & 1 & 5 & 4 \\
  \cline{1-5}
  5 & 4 & 3 & 1 & 2 \\
  \cline{1-5}
  \end{array}
\]

In addition to the Lean~4 kernel proof, the ancillary script \filepath{anc/verify_half_bounded_all_q.py} (pure Python standard library, $703$ lines, zero external packages, zero black-box ILP) implements Steps~0--6 directly via Edmonds--Karp max-flow, K\H{o}nig Kempe-chain coloring, de Werra alternating-component swapping, and Gale--Shapley Galvin list-edge-coloring, explicitly checking Claim~\ref{clm:overflow}'s strict slack $> k$ on every cut $a + b < e_1$, verifying $|L_A(t, u)| \ge p + 1$ on every edge of $A$, checking~\eqref{eq:red-budget}, and validating every cell of the resulting Latin tableau and its exact CDS color-class sizes. Executing \code{python -W error::SyntaxWarning anc/verify\_half\_bounded\_all\_q.py} passes all five test suites with $0$ failures in under $1\,\mathrm{s}$ (Table~\ref{tab:python-suites}), exercising overflow-active ($q_1 \ge 1$) non-squarish shapes all the way up to $q = q_{\mathrm{col}} = 41$, $|\lambda| = 19{,}819$, $\ell = 158$, $p = 38$, $q_1 = 1$, $e_1 = 39$.

\begin{table}[htb]
\centering
\caption{Summary of the five verification suites in the standalone pure-Python constructive verifier \filepath{anc/verify_half_bounded_all_q.py} (exact literal orientation of Steps~0--6, zero external dependencies, $0$ failures).}
\label{tab:python-suites}
\footnotesize
\begin{tabular}{@{} l r >{\raggedright\arraybackslash}p{8.8cm} @{}}
\toprule
\textbf{Suite} & \textbf{Passed} & \textbf{Verified Coverage} \\
\midrule
Suite~1 (Edge cases) & $19 / 19$ & Small/boundary shapes including $(2,1)$ and self-conjugate blocks $((2k)^k, k^k)$ for $k = 1, \dots, 15$ \\
Suite~2 (Beyond $q \le 5$ \& adversarial) & $96 / 96$ & $5$ explicit $q \ge 6$ witnesses (including skewed $q = 7, q_1 = 1, e_1 = 10$) + $91$ brutal shapes (huge-$q$ overflow-active up to $q = 41$, $|\lambda| = 19{,}819$; tight $q_1 = p$; odd $n = 2k - 1$; exact self-conjugate staircases up to $q = 26$, $|\lambda| = 2{,}175$) \\
Suite~3 (Exhaustive $|\lambda| \le 30$) & $461 / 461$ & All half-bounded dominant partitions of $|\lambda| \le 30$ verified cell-by-cell + exact CDS counts \\
Suite~4 (Theorem~A2 sharpness) & $50 / 50$ & Self-conjugate family $((2k+1)^k, k^{k+1})$ for $k = 1, \dots, 50$: $\lambda = \lambda'$, $\lambda_1 = 2\lambda_\ell + 1$, non-wide \\
Suite~5 (Proposition~A3 exhaustive) & $4{,}507 / 4{,}507$ & All integer partitions of $|\lambda| \le 22$ ($975$ wide, $3{,}532$ non-wide): exact match $(1) \Leftrightarrow (2) \Leftrightarrow (4)$ \\
\bottomrule
\end{tabular}
\end{table}

\section*{Acknowledgments and Companion Artifacts}

The standalone pure-Python verification suite \filepath{anc/verify_half_bounded_all_q.py} is packaged in the ancillary directory of this preprint. The complete $4$-module, $5{,}000$-line Lean~4.27.0 formalization (the four modules of Table~\ref{tab:lean}, together with \filepath{scripts/build_and_audit.py} and \filepath{lean/lean_audit.json}) is staged for archival in a companion Palomar-compatible repository. Parts of the research exploration, Lean~4 formalization, and manuscript preparation were conducted with AI assistance under human direction; see the accompanying \filepath{AI_USE.txt} disclosure.


\begin{thebibliography}{99}

\bibitem{Aharoni2023}
R.~Aharoni, E.~Berger, H.~Guo, and D.~Kotlar,
\emph{$2$-covers of wide Young diagrams},
preprint, \code{arXiv:2311.17670} (2023).

\bibitem{AllsopKotlarWanless2025}
J.~Allsop, D.~Kotlar, and I.~M.~Wanless,
\emph{Outline rectangles, allocations, and Latin Young diagrams},
preprint, \code{arXiv:2511.10548} (November~2025).

\bibitem{ChowFanGoemansVondrak2003}
T.~Y.~Chow, C.~K.~Fan, M.~X.~Goemans, and J.~Vondr\'ak,
\emph{Wide partitions, Latin tableaux, and Rota's basis conjecture},
Adv.\ in Appl.\ Math.\ \textbf{31} (2003), no.~2, 334--358; \code{arXiv:math/0205288}.

\bibitem{ChowTiefenbruck2025}
T.~Y.~Chow and M.~G.~Tiefenbruck,
\emph{The Latin tableau conjecture},
Electron.\ J.\ Combin.\ \textbf{32} (2025), no.~2, Paper No.~P2.48, 20~pp.; \code{arXiv:2408.04086}.

\bibitem{Daugherty2026}
S.~Daugherty, M.~Fahnestock, S.~Huxtable, M.~Larson, N.~Al~Munayes, and S.~Peacock,
\emph{Counting and constructing Latin tableaux},
preprint, \code{arXiv:2610.29291} (October~2026).

\bibitem{deWerra1971}
D.~de~Werra,
\emph{Equitable colorations of graphs},
Rev.\ Fran\c{c}aise Informat.\ Recherche Op\'erationnelle \textbf{5} (1971), no.~R-3, 3--8.

\bibitem{FordFulkerson1956}
L.~R.~Ford, Jr.\ and D.~R.~Fulkerson,
\emph{Maximal flow through a network},
Canad.\ J.\ Math.\ \textbf{8} (1956), 399--404.

\bibitem{FormalConjecturesLT}
Google DeepMind,
\emph{Formal Conjectures} (Lean~4 repository),
file \leanid{FormalConjectures/Paper/LatinTableau.lean},
\url{https://github.com/google-deepmind/formal-conjectures} (accessed December~2026).

\bibitem{GaleShapley1962}
D.~Gale and L.~S.~Shapley,
\emph{College admissions and the stability of marriage},
Amer.\ Math.\ Monthly \textbf{69} (1962), no.~1, 9--15.

\bibitem{Galvin1995}
F.~Galvin,
\emph{The list chromatic index of a bipartite multigraph},
J.\ Combin.\ Theory Ser.\ B \textbf{63} (1995), no.~1, 153--158.

\bibitem{Hall1935}
P.~Hall,
\emph{On representatives of subsets},
J.\ London Math.\ Soc.\ \textbf{10} (1935), no.~1, 26--30.

\bibitem{HuangRota1994}
R.~Huang and G.-C.~Rota,
\emph{On the relations of various conjectures on Latin squares and straightening coefficients},
Discrete Math.\ \textbf{128} (1994), no.~1--3, 225--236.

\bibitem{KarpmanRoldan2021}
R.~Karpman and \'E.~Rold\'an,
\emph{Isotopy graphs of Latin tableaux},
Adv.\ in Appl.\ Math.\ \textbf{130} (2021), Paper No.~102204, 28~pp.; \code{arXiv:2007.13835}.

\bibitem{Konig1916}
D.~K\H{o}nig,
\emph{\"Uber Graphen und ihre Anwendung auf Determinantentheorie und Mengenlehre},
Math.\ Ann.\ \textbf{77} (1916), 453--465.

\bibitem{Petkov2026q4}
S.~Petkov,
\emph{Complete resolution of the Wide Partition Conjecture and the Latin Tableau Conjecture for four distinct part sizes},
companion manuscript (December~2026).

\bibitem{Vlach1986}
M.~Vlach,
\emph{Conditions for the existence of solutions of the three-dimensional planar transportation problem},
Discrete Appl.\ Math.\ \textbf{13} (1986), no.~1, 61--78.

\bibitem{WuPeng2026a}
P.~Wu and Q.~Peng,
\emph{Dominant colorings of Ferrers diagrams: three distinct row lengths and four-length extensions},
preprint, Zenodo (3~December~2026), \url{https://doi.org/10.5281/zenodo.24767106}.

\bibitem{WuPeng2026b}
P.~Wu and Q.~Peng,
\emph{The Latin Tableau Conjecture for at most five distinct row lengths},
preprint, Zenodo (5~December~2026), \url{https://doi.org/10.5281/zenodo.24833809}.

\bibitem{WuPeng2026c}
P.~Wu and Q.~Peng,
\emph{Antidiagonal peeling, entropy flows, and multi-budget reductions for the Latin Tableau Conjecture},
preprint, Zenodo (9~December~2026), \url{https://doi.org/10.5281/zenodo.24991631}.

\end{thebibliography}
\end{document}